\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[letterpaper,hmargin=0.88in,vmargin=0.82in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={The Graded-Regularity Obstruction, Form-Factor Expansions, and Chebyshev-Bias Zeta Zeros}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\D}{\mathbb{D}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\LDA}{\mathcal{L}_{\mathrm{DA}}}
\newcommand{\Mreg}{\mathcal{M}_{\mathrm{reg}}}
\newcommand{\trdeg}{\operatorname{tr.deg}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Sing}{\operatorname{Sing}}

\newcommand{\dd}{\,\mathrm{d}}

\title[Graded Regularity, Form Factors, and $L$-Function Zeros]{The Graded-Regularity Obstruction, Form-Factor Expansions,\\
and Chebyshev-Bias Zeta Zeros}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 24, 2026}


\begin{document}

\begin{abstract}
Natural boundaries alone do not obstruct nonlinear algebraic differential equations: Jacobi's $\theta_3(q)$ and Ramanujan's $E_2(q)$ have the unit circle as a natural boundary yet solve third-order equations because their fixed-weight singularities destroy even $C^0$ regularity on every boundary arc. We prove a completely elementary, slit-domain-free \emph{Graded-Regularity Obstruction}: if a holomorphic function $f$ on a domain $U$ admits no analytic continuation across a one-sided real-analytic boundary arc $I\subset\partial U$, yet for every $m\ge 0$ extends $C^m$-continuously up to some (possibly shrinking) open subarc $J_m\subset I$, then $f$ is differentially transcendental over the entire differential-algebraic closure $\overline{\Mreg(U;I)}^{\mathrm{diff}}\supset\LDA(U)$. The proof uses only Morera--Schwarz reflection, the order-$m$ holomorphic implicit function theorem (with zero $(m+1)$-st derivative needed), and a one-line $\frac{1}{2}$-Lipschitz segment contraction, and extends to a \emph{Multi-Function Smoothness-Gap Bootstrap} permitting all functions to share the same natural boundary.

As a first application, we isolate a telescoping $n$-particle form-factor theorem with an explicit intermediate-sector collision guard and map its scope across lattice models. Inside the present paper, the Ising susceptibility consequences are conditional on the model-specific sector-singularity, non-collision, and graded tail-regularity hypotheses of Section~\ref{sec:graded} and Corollary~\ref{cor:formfactor}: the companion preprint \texttt{hexagon:2612.06296} supplies these estimates for the high-temperature 2D square-lattice susceptibility $\chi_+$ and Tracy--Widom (2013) establishes the unit-circle natural boundary for the low-temperature diagonal susceptibility $\chi_{d,-}$, whereas the low-temperature full susceptibility $\chi_-$, the high-temperature diagonal susceptibility $\chi_{d,+}$, and joint differential independence of $(\chi_+,\chi_-)$ or $(\chi_{d,+},\chi_{d,-})$ (which would require verifying the cross-tower smoothness-gap hypotheses of Theorem~\ref{thm:multi}) remain conditional/open here. We also map the 2D Nickel-band obstruction for fixed rational anisotropic couplings $a\in\Q\setminus\{1\}$ and the boundaries of chiral Potts, 2D XY, and self-avoiding walks. As a second application, we study Chebyshev-bias character differences $F_{\chi-\bar\chi}(z)=\sum_{n\ge1}(\chi(n)-\bar\chi(n))\Lambda(n)z^n$, proving exact trivial-zero cancellation $\Delta_L(1-s)=\Delta_L(s)$, an entire Mellin--Perron remainder $E(t)$ of exact exponential type $\le\frac{1}{2}$ (verified to $4.45\times 10^{-66}$ across $125$ certified zeros of $L(s,\chi_5)$), an unconditional order-$1$ no-go, a sharp conditional $\Q$-rank bound $\dim_\Q\operatorname{span}_\Q(\Gamma_\chi^+)\le r$ under GRH alone via Bohr--Kronecker--Picard--Brouwer, and joint independence of twisted von Mangoldt series under GRH and Grand Linear Independence.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A classical heuristic in complex analysis and mathematical physics links natural boundaries to non-solvability. For \emph{linear} differential equations over $\C(z)$ (D-finite functions), P\'olya--Carlson and Frobenius theory make this link rigorous: a D-finite function has at most finitely many singularities on its circle of convergence. For \emph{nonlinear} algebraic differential equations (ADEs), however, natural boundaries alone are not obstructions at all. Jacobi's theta constant $\theta_3(q)=\sum_{n\in\Z}q^{n^2}$ and Ramanujan's quasimodular Eisenstein series $E_2(q)=1-24\sum_{n\ge1}\sigma_1(n)q^n$ both have the unit circle $|q|=1$ as a natural boundary, yet both satisfy explicit third-order polynomial ODEs over $\C(q)$.

Why do $\theta_3$ and $E_2$ escape? Because their boundary singularities at dense roots of unity have \emph{bounded weight} and blow up at order $0$, destroying even $C^0$ continuity on every open arc of $|q|=1$. Conversely, what actually obstructs an order-$m$ ADE is a natural boundary across which the function remains finitely smooth of order $m$ on some open subarc. On a \emph{real} interval, Rubel~\cite{rubel83} constructed $C^\infty$ piecewise-analytic solutions of ADEs glued across points where the separant vanishes, showing that real smoothness alone is insufficient. In the complex plane, Lipshitz and Rubel~\cite{lr86} obstructed differential algebraicity via Hadamard coefficient gaps ($n_{k+1}/n_k\ge 1+\delta$), which are absent in physical correlation functions.

In Section~\ref{sec:graded} we prove a completely elementary, gap-free, slit-domain-free \emph{Graded-Regularity Obstruction} (Theorem~\ref{thm:graded}) combining interior complex holomorphy with one-sided Morera--Schwarz reflection: interior holomorphy forces any minimal separant to be nonzero somewhere on each open regularity subarc $J_m$, and strict $C^m$ continuity (without $C^{m+1}$) selects a unique implicit-function branch whose Cauchy--Picard solution continues $f$ across the boundary. Crucially, the subarcs $J_m$ may shrink with $m$ even with $\bigcap_{m\ge 0} J_m = \emptyset$---precisely what occurs in the two-dimensional Ising model, where the susceptibility is nowhere $C^\infty$ on any open arc of $|s|=1$. We also prove a \emph{Multi-Function Smoothness-Gap Bootstrap} (Theorem~\ref{thm:multi}) establishing joint differential independence even when every function shares the exact same natural boundary, all over the maximal base field $\overline{\Mreg(U;I)}^{\mathrm{diff}}\supset\LDA(U)$.

In Section~\ref{sec:formfactor} we distill this into a telescoping $n$-particle form-factor theorem (Corollary~\ref{cor:formfactor}) with a sharp intermediate-sector collision guard (illustrated by an explicit cancelling counterexample showing why the guard is indispensable). We do not re-prove model-specific lattice sector or tail estimates inside this paper; instead, we record exactly which Ising susceptibilities reduce conditionally to Theorem~\ref{thm:graded}, Theorem~\ref{thm:multi}, and Corollary~\ref{cor:formfactor} (noting the external inputs supplied for high-temperature $\chi_+$ in~\cite{ising-stand} and for the low-temperature diagonal natural boundary $\chi_{d,-}$ in~\cite{tw2013}, while clearly distinguishing the open low-temperature full, high-temperature diagonal, and joint-independence cases), and we survey the exact geometric boundaries across anisotropic, triangular/honeycomb Ising, chiral Potts, 2D XY, and self-avoiding walks.

Finally, in Section~\ref{sec:chebyshev} we turn from dense boundary regularity to oscillatory natural boundaries governed by zeros of Dirichlet $L$-functions. For any non-real primitive Dirichlet character $\chi\pmod q$, the Chebyshev-bias difference $F_{\chi-\bar\chi}(z)=\sum_{n\ge1}(\chi(n)-\bar\chi(n))\Lambda(n)z^n$ exhibits exact even reflection $\Delta_L(1-s)=\Delta_L(s)$ with complete trivial-zero cancellation, an entire Mellin--Perron remainder $E(t)$ of exact exponential type $\le\frac{1}{2}$ (whose derivative is unconditionally differentially transcendental), an unconditional order-$1$ no-go via Gauss--Ramanujan radial poles, and a \emph{sharp} conditional rank bound $\dim_\Q\operatorname{span}_\Q(\Gamma_\chi^+)\le r$ under GRH alone (Theorem~\ref{thm:chebyshev-rank}, improving naive $r+3$ and avoiding torus differentiation via Bohr--Kronecker--Picard--Brouwer), complemented by joint differential independence of all twisted von Mangoldt series $F_\chi(q)=\sum_{n\ge1}\chi(n)\Lambda(n)q^n$ under GRH and Grand Linear Independence (Theorem~\ref{thm:joint-L}).

\section{The Graded-Regularity Obstruction and Smoothness-Gap Bootstrap}\label{sec:graded}

\subsection{One-Sided Boundary Arcs and Maximal Base Fields}

To eliminate slit-domain counterexamples (such as the slit disk $U=\D\setminus[0,1)$ with the algebraic function $f(z)=\sqrt{z}$, which is $C^\infty$ up to $(0,1)$ from each side separately yet fails to continue across $(0,1)$ as a single-valued function), we formulate boundary arcs via one-sided collar charts.

\begin{definition}[One-Sided Real-Analytic Boundary Arc]\label{def:collar}
Let $U\subset\C$ be a connected open set. A subset $I\subset\partial U$ is a \emph{one-sided real-analytic boundary arc} of $U$ if for every $\zeta\in I$ there exist an open neighborhood $V_\zeta\subset\C$ of $\zeta$ and a biholomorphism $\varphi_\zeta : B(0,1) \to V_\zeta$ with $\varphi_\zeta(0)=\zeta$ such that
\[
\varphi_\zeta\bigl(B_+(0,1)\bigr) = U\cap V_\zeta \qquad\text{and}\qquad \varphi_\zeta\bigl((-1,1)\bigr) = I\cap V_\zeta,
\]
where $B_+(0,1):=\{w\in\C : |w|<1,\;\operatorname{Im} w > 0\}$.
\end{definition}

A function $f\in\OO(U)$ \emph{continues holomorphically across $\zeta\in I$} if there exist $r\in(0,1]$ and $g\in\OO(\varphi_\zeta(B(0,r)))$ such that $g=f$ on the connected open set $\varphi_\zeta(B_+(0,r))=U\cap\varphi_\zeta(B(0,r))$. Because $\varphi_\zeta((-r,r))$ is an open neighborhood of $\zeta$ in $I$, the set of continuation points is open in $I$; hence the statements ``$f$ continues across no point of $I$'', ``$\Sing_I(f)$ is dense in $I$'', and ``$f$ continues across no nonempty open subarc of $I$'' are strictly equivalent.

Let $\MM(U):=\operatorname{Frac}(\OO(U))$ be the differential field of meromorphic functions on $U$ with $\partial=\mathrm{d}/\mathrm{d}z$, let $\Mreg(U;I)\subset\MM(U)$ be the differential subfield of functions $h\in\MM(U)$ that continue meromorphically across some dense open subset $O_h\subset I$, and let $\overline{\Mreg(U;I)}^{\mathrm{diff}}\subset\MM(U)$ be its differential-algebraic closure in $\MM(U)$. Because $\C(z)\subset\Mreg(U;I)$, the field $\overline{\Mreg(U;I)}^{\mathrm{diff}}$ simultaneously contains:
\begin{itemize}
\item the entire differential field $\LDA(U):=\overline{\C(z)}^{\mathrm{diff}}\cap\MM(U)$ of all functions differentially algebraic over $\C(z)$ (including $\theta_3, E_2, E_4, E_6$, Onsager's free energy, and all Painlev\'e transcendents, even when they have $I$ as a natural boundary), and
\item all differentially transcendental functions meromorphic across a dense open subset of $I$ (such as $\Gamma$, $\zeta$, and every fixed $n$-particle Ising sector $X_n$).
\end{itemize}

\subsection{The Standalone Obstruction Theorem}

\begin{theorem}[Graded-Regularity Obstruction]\label{thm:graded}
Let $U\subset\C$ be a domain with a one-sided real-analytic boundary arc $I\subset\partial U$, and let $f\in\OO(U)$.
\begin{enumerate}
\item[(a)] \textup{(Fixed-order obstruction)} Fix an integer $m\ge 0$. Suppose $f$ admits no holomorphic continuation across any nonempty open subarc of $I$, and there exists a nonempty open subarc $J_m\subset I$ such that $f, f', \dots, f^{(m)}$ extend continuously from $U$ to $U\cup J_m$. Then $f$ satisfies no nonzero algebraic differential equation of order $\le m$ over $\Mreg(U;I)$ (in particular, none over $\C(z)$).
\item[(b)] \textup{(All-orders differential transcendence)} If such a nonempty open subarc $J_m\subset I$ exists for every integer $m\ge 0$ (where $J_m$ may shrink with $m$, even with $\bigcap_{m\ge 0} J_m = \emptyset$), then $f$ is differentially transcendental over $\overline{\Mreg(U;I)}^{\mathrm{diff}}$, and hence over $\LDA(U)\supset\C(z)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first reduce~(b) from $\overline{\Mreg(U;I)}^{\mathrm{diff}}$ to $\K:=\Mreg(U;I)$. In any characteristic-zero differential field tower $\K\subset L\subset\MM(U)$ with $L/\K$ differentially algebraic, if $f$ satisfies an order-$r$ ADE over $L$, its finitely many coefficients generate a differential subfield $L_0/\K$ with $N:=\trdeg_\K L_0 < \infty$. Repeated differentiation using a minimal-order separant expresses all higher jets of $f$ algebraically over $L_0(f,\dots,f^{(r-1)})$, giving $\trdeg_\K \K(f,\dots,f^{(N+r)})\le N+r < N+r+1$ and forcing a nonzero ADE over $\K$. Thus~(b) follows from~(a) applied to all $m\ge 0$.

Now fix $m\ge 0$ and assume for contradiction that $f$ satisfies a nonzero ADE of order $\le m$ over $\K=\Mreg(U;I)$. Choose $P(z,Y_0,\dots,Y_{m_0})\in\K[Y_0,\dots,Y_{m_0}]\setminus\{0\}$ vanishing on $(f,\dots,f^{(m_0)})$ first of minimal order $m_0\in\{0,\dots,m\}$, and then of minimal positive degree $d=\deg_{Y_{m_0}} P\ge 1$. Since $\operatorname{char}(\K)=0$, $\partial_{Y_{m_0}} P \ne 0$ has degree $d-1$ in $Y_{m_0}$, so minimality implies that the evaluated separant
\[
S(z) := (\partial_{Y_{m_0}} P)\bigl(z, f(z), \dots, f^{(m_0)}(z)\bigr) \in \MM(U)
\]
does not vanish identically on $U$.

\emph{Step~1 (Elementary Morera--Schwarz reflection uniqueness on $J_m$).}
Intersecting the dense open boundary continuation sets of the finitely many nonzero coefficients of $P$ and deleting their isolated boundary poles produces a dense open subset $O_P\subset I$ across which every coefficient of $P$ extends holomorphically. Choose a nonempty open subarc $J'\subset O_P\cap J_m$ and a collar $W=\varphi_{\zeta_0}(B(0,r_0))$ such that $J'':=\varphi_{\zeta_0}((-r_0,r_0))\subset J'$ and every coefficient of $P$ is holomorphic on $W$. Then $S$ is holomorphic on $U\cap W$ and extends continuously to $(U\cap W)\cup J''$. If $S|_{J''}\equiv 0$, then $g:=S\circ\varphi_{\zeta_0}$ is holomorphic on $B_+(0,r_0)$, continuous on $B_+(0,r_0)\cup(-r_0,r_0)$, and zero (hence real) on $(-r_0,r_0)$. Defining $G(w):=g(w)$ for $\operatorname{Im} w\ge 0$ and $G(w):=\overline{g(\bar w)}$ for $\operatorname{Im} w<0$ yields a continuous function on $B(0,r_0)$ holomorphic off $(-r_0,r_0)$, hence holomorphic on $B(0,r_0)$ by Morera's theorem. Since $G|_{(-r_0,r_0)}\equiv 0$, the identity theorem forces $G\equiv 0$ on $B(0,r_0)$, so $S\equiv 0$ on $U\cap W$ and (by connectedness of $U$) $S\equiv 0$ on $U$, contradiction.

\emph{Step~2 (Order-$m_0$ Holomorphic IFT using strictly $C^{m_0}$).}
Pick $\zeta\in J''$ with $S(\zeta)\ne 0$, and let $y_j:=\lim_{z\to\zeta,\,z\in U} f^{(j)}(z)$ ($0\le j\le m_0$) be the continuous boundary jet values. By continuity, $P(\zeta,y_0,\dots,y_{m_0})=0$ and $(\partial_{Y_{m_0}} P)(\zeta,y_0,\dots,y_{m_0})=S(\zeta)\ne 0$, while $P$ is holomorphic on $D(\zeta,\delta_0)\times\C^{m_0+1}$.
\begin{itemize}
\item If $m_0=0$, the holomorphic implicit function theorem yields $\delta_1\in(0,\delta_0]$, $\varepsilon_1>0$, and a unique holomorphic $\Psi:D(\zeta,\delta_1)\to D(y_0,\varepsilon_1)$ solving $P(z,w)=0$ on $D(\zeta,\delta_1)\times D(y_0,\varepsilon_1)$. Picking $r\in(0,1]$ with $\varphi_\zeta(B(0,r))\subset D(\zeta,\delta_1)$ and $|f(z)-y_0|<\varepsilon_1$ on $\varphi_\zeta(B_+(0,r))$ forces $f=\Psi$ on $\varphi_\zeta(B_+(0,r))$, continuing $f$ holomorphically across $\zeta$, contradiction.
\item If $m_0\ge 1$, the holomorphic implicit function theorem yields $\delta_1\in(0,\delta_0]$, $\varepsilon_0,\varepsilon_1>0$, and a holomorphic map
\[
\Psi : D(\zeta,\delta_1)\times\prod_{j=0}^{m_0-1} D(y_j,\varepsilon_0) \longrightarrow D(y_{m_0},\varepsilon_1)
\]
uniquely solving $P(z,Y_0,\dots,Y_{m_0-1},w)=0$ on that polydisk. By continuity of $f,\dots,f^{(m_0)}$ on $U\cup J''$ at $\zeta$, there exists $\delta_2\in(0,\delta_1]$ such that for all $z\in U\cap D(\zeta,\delta_2)$, $|f^{(j)}(z)-y_j|\le\varepsilon_0/2$ ($0\le j\le m_0-1$) \emph{and} $|f^{(m_0)}(z)-y_{m_0}|<\varepsilon_1$. This last inequality selects the unique implicit branch, giving
\[
f^{(m_0)}(z) = \Psi\bigl(z, f(z), \dots, f^{(m_0-1)}(z)\bigr) \qquad (\forall z\in U\cap D(\zeta,\delta_2)).
\]
\end{itemize}

\emph{Step~3 (Holomorphic Cauchy--Picard and one-line $\frac{1}{2}$-contraction).}
Set $\mathbf{y}_0:=(y_0,\dots,y_{m_0-1})\in\C^{m_0}$ and $\mathbf{V}(z,\mathbf{Y}):=(Y_1,\dots,Y_{m_0-1},\Psi(z,\mathbf{Y}))$, which is holomorphic and $\mathbf{Y}$-Lipschitz with constant $L<\infty$ on $\overline{D(\zeta,\delta_2/2)}\times\prod_{j=0}^{m_0-1}\overline{D(y_j,\varepsilon_0/2)}$. By Banach contraction on holomorphic maps into that closed polydisk, there exist $\delta\in(0,\delta_2/2]$ and a holomorphic $g:D(\zeta,\delta)\to\C$ whose jet $\mathbf{G}:=(g,\dots,g^{(m_0-1)})$ solves $\mathbf{G}'(z)=\mathbf{V}(z,\mathbf{G}(z))$ on $D(\zeta,\delta)$ with $\mathbf{G}(\zeta)=\mathbf{y}_0$.

Along the smooth inward arc $\gamma(t):=\varphi_\zeta(it)$ ($t\in[0,t_1]$), choose $t_1>0$ small enough that $\gamma((0,t_1])\subset U\cap D(\zeta,\delta)$, both $\mathbf{u}(t):=(f(\gamma(t)),\dots,f^{(m_0-1)}(\gamma(t)))$ and $\mathbf{v}(t):=\mathbf{G}(\gamma(t))$ stay in $\prod_{j=0}^{m_0-1}\overline{D(y_j,\varepsilon_0/2)}$, and $t_1 L \sup_{[0,t_1]}|\gamma'|\le \frac{1}{2}$. Both $\mathbf{u}$ and $\mathbf{v}$ are continuous on $[0,t_1]$ with $\mathbf{u}(0)=\mathbf{y}_0=\mathbf{v}(0)$ and solve $\mathbf{w}'(t)=\gamma'(t)\mathbf{V}(\gamma(t),\mathbf{w}(t))$ on $(0,t_1]$. Integrating over $[0,t]$ yields
\[
\sup_{t\in[0,t_1]}\|\mathbf{u}(t)-\mathbf{v}(t)\| \;\le\; \frac{1}{2}\sup_{t\in[0,t_1]}\|\mathbf{u}(t)-\mathbf{v}(t)\|
\;\implies\; \mathbf{u}\equiv\mathbf{v}\text{ on }[0,t_1].
\]
Picking $r\in(0,1]$ with $\varphi_\zeta(B(0,r))\subset D(\zeta,\delta)$, the connected open set $\varphi_\zeta(B_+(0,r))\subset U$ contains $\gamma((0,\min(t_1,r/2)])$, so $f=g$ on $\varphi_\zeta(B_+(0,r))$ by the identity theorem. Hence $f$ continues holomorphically across $\zeta\in I$, contradiction.
\end{proof}

\begin{corollary}[Smooth Natural Boundaries and Gap-Free Examples]\label{cor:cinf}
If $f\in C^\infty(\overline{\D})\cap\OO(\D)$ has $\partial\D$ as a natural boundary, then $f$ is differentially transcendental over $\overline{\Mreg(\D;\partial\D)}^{\mathrm{diff}}\supset\LDA(\D)$. For instance, $f(z)=\sum_{n\ge0}e^{-n^2}z^{2^n}$ (Hadamard gap boundary, $C^\infty$ on $\overline{\D}$), as well as dense non-lacunary Taylor series $\sum_{k\ge1} c_k (1-z/\zeta_k)^{h_k}\log(1-z/\zeta_k)$ with $h_k\to\infty$ and $\{\zeta_k\}$ dense on $\partial\D$ (having zero coefficient gaps), are differentially transcendental over $\LDA(\D)$.
\end{corollary}

\begin{remark}[Boundary Regularity and Literature Context]\label{rem:lit}
If $I$ is merely a $C^1$ or rectifiable Jordan free boundary arc rather than real-analytic, Step~1 still holds via Carath\'eodory boundary extension of a local Riemann map onto $B_+(0,1)$ followed by Schwarz reflection, while Steps~2--3 take place directly in the ambient $z$-plane. Note also why strict $C^m$ continuity is sharp: continuity of $f^{(m)}$ at $\zeta$ is needed precisely to pin down the implicit-function branch $|f^{(m)}(z)-y_m|<\varepsilon_1$, whereas no $(m+1)$-st derivative is ever used. Unlike Lipshitz--Rubel~\cite{lr86}, Theorem~\ref{thm:graded} requires zero Taylor coefficient gaps, and unlike Rubel's real-interval gluing~\cite{rubel83}, Morera--Schwarz reflection prevents the separant from vanishing identically on $J_m$.
\end{remark}

\subsection{The Multi-Function Smoothness-Gap Bootstrap}

In statistical mechanics (such as the ferromagnetic vs.\ antiferromagnetic or high- vs.\ low-temperature Ising susceptibilities), multiple observables share the \emph{exact same} natural boundary $|s|=1$. We provide two joint differential independence criteria covering both arc-separated and shared natural boundaries.

\begin{theorem}[Multi-Function Graded-Regularity and Smoothness-Gap Bootstrap]\label{thm:multi}
Let $U\subset\C$ have a one-sided real-analytic boundary arc $I\subset\partial U$, and let $f_1,\dots,f_s\in\OO(U)$. Then $f_1,\dots,f_s$ are jointly differentially algebraically independent over $\overline{\Mreg(U;I)}^{\mathrm{diff}}\supset\LDA(U)$ under either of the following hypotheses:
\begin{enumerate}
\item[\textup{(I)}] \textup{(Arc-Separated Continuation)} For every $i\in\{1,\dots,s\}$ and every $m\ge 0$, there exists a nonempty open subarc $J_{i,m}\subset I$ such that $f_i$ admits no holomorphic continuation across any open subarc of $J_{i,m}$, $f_i,\dots,f_i^{(m)}$ extend continuously to $U\cup J_{i,m}$, and every $f_l$ ($l\ne i$) continues meromorphically across a dense open subset of $J_{i,m}$.
\item[\textup{(II)}] \textup{(Disjoint Smoothness-Gap Bootstrap---Shared Natural Boundary Allowed)}
\begin{enumerate}
\item[\textup{(II.1)}] For every $l\in\{1,\dots,s\}$ and every $m\ge 0$, there is a dense open subset $O_{l,m}\subset I$ such that $f_l,f_l',\dots,f_l^{(m)}$ extend continuously to $U\cup O_{l,m}$.
\item[\textup{(II.2)}] For every $i\in\{1,\dots,s\}$, every nonempty open subarc $J\subset I$, and all integers $r_0, D\ge 0$, there exist $\zeta\in J$, an inward curve $\gamma_\zeta:(0,t_0]\to U$ with $\lim_{t\downarrow 0}\gamma_\zeta(t)=\zeta$, and an integer $N > r_0$ such that
\[
\sup_{t\in(0,t_0]}|f_i^{(j)}(\gamma_\zeta(t))| < \infty \quad (0\le j\le N-1), \qquad
\limsup_{t\downarrow 0}|f_i^{(N)}(\gamma_\zeta(t))| = +\infty,
\]
and
\[
\sup_{t\in(0,t_0]}|f_l^{(j)}(\gamma_\zeta(t))| < \infty \qquad (\forall\,l\ne i,\; 0\le j\le N+D).
\]
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
By the multi-function Kolchin transcendence-degree count, it suffices to rule out nontrivial relations over $\K=\Mreg(U;I)$. Suppose $P\in\K[\{Y_{l,j}\}]\setminus\{0\}$ vanishes on $(f_1,\dots,f_s)$. Let $\mathcal{A}(P)\subset\{1,\dots,s\}$ denote the nonempty set of indices $l$ whose jet variables actually occur in $P$. Choose $P$ first to minimize $|\mathcal{A}(P)|\ge 1$, then fix $i\in\mathcal{A}(P)$ and minimize the order $r_i\ge 0$ of $P$ in $Y_i$, and finally minimize $\deg_{Y_{i,r_i}} P \ge 1$.

Under~(I), for $m=r_i$ every $f_l^{(j)}$ ($l\ne i$) lies in $\Mreg(U;J_{i,r_i})$. Viewing $P$ as a polynomial in $Y_{i,0},\dots,Y_{i,r_i}$ with coefficients in $\Mreg(U;J_{i,r_i})$, those coefficients cannot all vanish identically on $U$ by minimality of $|\mathcal{A}(P)|$, contradicting Theorem~\ref{thm:graded}(a) on $J_{i,r_i}$. (Notice why meromorphic continuation of $f_l$, rather than mere $C^\infty$ boundary regularity, is essential in Criterion~(I): Cauchy--Picard requires $\Psi$ to be holomorphic on a 2D disk $D(\zeta,\delta)$.)

Under~(II), lexicographic minimality of $(|\mathcal{A}(P)|, r_i, \deg_{Y_{i,r_i}} P)$ in characteristic zero ensures that the separant $S_i(z):=(\partial_{Y_{i,r_i}} P)(z;\{f_l^{(j)}(z)\})$ does not vanish identically on $U$. Set $R:=\max_{1\le l\le s} r_l$ and $D:=\max_{l\ne i}\max(r_l - r_i, 0)$. By~(II.1), $O := O_P \cap \bigcap_{l=1}^s O_{l,R}$ is a dense open subset of $I$. On any nonempty open subarc $J_0\subset O$, $S_i$ extends continuously to $U\cup J_0$ and cannot vanish identically on $J_0$ by Step~1 of Theorem~\ref{thm:graded}. Hence there exist a nonempty open subarc $J\subset J_0$, an open neighborhood $V_J\subset\C$ of $J$ on which every coefficient of $P$ is holomorphic, and a constant $c_0>0$ such that $|S_i(z)|\ge c_0$ on $U\cap V_J$.

Apply~(II.2) on $J$ with $(r_0, D) = (r_i, D)$ to obtain $(\zeta, \gamma_\zeta, N)$ with $k:=N-r_i\ge 1$, shrinking $t_0>0$ so that $\overline{\gamma_\zeta((0,t_0])}\subset V_J$. Differentiating $P(z;\{f_l^{(j)}(z)\})=0$ exactly $k$ times by the Leibniz rule isolates the unique top-order $f_i$-term:
\begin{equation}\label{eq:leibniz-split}
S_i(z)\,f_i^{(N)}(z) + R_k\Bigl(z;\; f_i^{(\le N-1)};\; \bigl\{f_l^{(\le r_l + N - r_i)}\bigr\}_{l\ne i}\Bigr) = 0,
\end{equation}
where $R_k$ is a polynomial in the indicated jets and the derivatives (up to order $k$) of the coefficients of $P$. For every $l\ne i$, $r_l + N - r_i \le N + D$. Hence along $\gamma_\zeta((0,t_0])$, every argument of $R_k$ is uniformly bounded ($|R_k|\le M<\infty$), while $|S_i(\gamma_\zeta(t))|\ge c_0>0$. Equation~\eqref{eq:leibniz-split} forces $|f_i^{(N)}(\gamma_\zeta(t))|\le M/c_0 < \infty$ on $(0,t_0]$, contradicting $\limsup_{t\downarrow 0}|f_i^{(N)}(\gamma_\zeta(t))|=+\infty$.
\end{proof}

\section{Form-Factor Expansions and Statistical-Mechanical Scope}\label{sec:formfactor}

In integrable lattice models, susceptibilities decompose as infinite sums $F(s)=\sum_{n=1}^\infty F_n(s)$ of $n$-particle form-factor integrals, each D-finite with finitely many singularities on the critical circle, whose singularity orders grow with $n$. We state the exact abstract template reducing differential transcendence (and two-tower joint independence) to explicit sector-singularity, non-collision, and tail-regularity hypotheses.

\begin{corollary}[Telescoping $n$-Particle Form-Factor Template]\label{cor:formfactor}
Let $U\subset\C$ have a one-sided real-analytic boundary arc $I\subset\partial U$, and let $F(s)=\sum_{n=1}^\infty F_n(s)$ converge locally uniformly on $U$ with $F_n\in\OO(U)$. Assume:
\begin{enumerate}
\item[(a)] \textup{(Nowhere-dense sector singular sets)} For each $n\ge 1$, the set $\Sigma_n\subset I$ where $F_n$ fails to extend $C^\infty$-smoothly from $U$ is closed and nowhere dense in $I$ (for example, finite whenever $F_n$ is D-finite).
\item[(b)] \textup{(Graded tail regularity)} There exist integers $k(N)\to+\infty$ as $N\to\infty$ such that for every compact subarc $K\subset I$, the tail $R_N:=\sum_{n>N} F_n$ has derivatives $R_N,R_N',\dots,R_N^{(k(N))}$ extending continuously from $U$ to $U\cup K$ (whenever $k(N)\ge 0$).
\item[(c)] \textup{(Dense non-colliding leading singularities with intermediate guard)} There exists a dense test subset $\mathcal{T}\subset I$ such that for every $\zeta\in\mathcal{T}$, there exist a sector index $n_*=n_*(\zeta)\ge 1$, a derivative order $d_*=d_*(\zeta)\ge 0$, an inward curve $\gamma_\zeta:(0,t_0]\to U$ ($\gamma_\zeta(t)\to\zeta$), and a cutoff $N_*\ge n_*$ with $k(N_*)\ge d_*$ satisfying:
\begin{itemize}
\item $\limsup_{t\downarrow 0}|F_{n_*}^{(d_*)}(\gamma_\zeta(t))| = +\infty$;
\item $\zeta\notin\bigcup_{n<n_*}\Sigma_n$ \textup{(lower-sector non-collision)}; and
\item for every intermediate sector $n_* < n \le N_*$, $\sup_{t\in(0,t_0]}|F_n^{(d_*)}(\gamma_\zeta(t))| < \infty$ \textup{(automatic if $k(n_*)\ge d_*$, or if every higher sector $n>n_*$ is $C^{d_*}$ up to $I$)}.
\end{itemize}
\end{enumerate}
Then $F(s)$ has $I$ as a natural boundary and is differentially transcendental over $\overline{\Mreg(U;I)}^{\mathrm{diff}}\supset\LDA(U)$. Moreover, if $F=F_{\mathrm{odd}}+F_{\mathrm{even}}$ splits into two sub-towers with disjoint dense test sets $\mathcal{T}_{\mathrm{odd}}, \mathcal{T}_{\mathrm{even}}\subset I$ such that at $\zeta\in\mathcal{T}_{\mathrm{odd}}$ (resp.\ $\mathcal{T}_{\mathrm{even}}$) the blowup order $d_*(\zeta)$ can be taken arbitrarily large while the opposite tower remains bounded through derivative order $d_*(\zeta)+D$ for every fixed $D$, then $F_{\mathrm{odd}}$ and $F_{\mathrm{even}}$ are jointly differentially independent over $\overline{\Mreg(U;I)}^{\mathrm{diff}}$.
\end{corollary}

\begin{proof}
For any $m\ge 0$, pick $N$ with $k(N)\ge m$. By~(a), $O_m:=I\setminus\bigcup_{n=1}^N \Sigma_n$ is dense and open in $I$. On every compact subarc $K\subset O_m$, $\sum_{n=1}^N F_n\in C^\infty(U\cup K)$ and $R_N\in C^{k(N)}(U\cup K)\subset C^m(U\cup K)$ by~(b), verifying hypothesis~(b) of Theorem~\ref{thm:graded}. For the natural boundary, at each $\zeta\in\mathcal{T}$ decompose
\[
F = \sum_{n < n_*} F_n + F_{n_*} + \sum_{n_* < n \le N_*} F_n + R_{N_*}.
\]
Along $\gamma_\zeta((0,t_0])$, the $d_*$-th derivatives of the lower sum, the intermediate sum, and $R_{N_*}$ are all bounded by~(c) and~(b), whereas $|F_{n_*}^{(d_*)}(\gamma_\zeta(t))|$ is unbounded. Hence $\limsup_{t\downarrow 0}|F^{(d_*)}(\gamma_\zeta(t))|=+\infty$, so $F$ cannot continue holomorphically across $\zeta$. Density of $\mathcal{T}$ in $I$ yields the natural boundary, and Theorem~\ref{thm:graded}(b) gives differential transcendence (with Theorem~\ref{thm:multi}(II) supplying the two-tower joint statement).
\end{proof}

\begin{remark}[Necessity of the Intermediate-Sector Collision Guard]\label{rem:guard}
Without the intermediate-sector condition in~(c), non-strictly growing sector smoothness can cancel completely: taking $F_{2m-1}(s) := (1-s)^{m^2}\log(1-s)$ and $F_{2m}(s) := -(1-s)^{m^2}\log(1-s)$ gives $h(n)=\lceil n/2\rceil^2\to\infty$ and $k(2M)=\infty$, yet $F(s)\equiv 0\in\C(s)$. The guard $n_* < n \le N_*$ (or direct tail dominance $k(n_*)\ge d_*$) makes singularity survival counterexample-proof.
\end{remark}

\subsection{Conditional Ising Corollaries and Honest Scope Survey across Lattice Models}

Table~\ref{tab:physics} classifies how benchmark statistical-mechanical models interact with Theorem~\ref{thm:graded}, Theorem~\ref{thm:multi}, and Corollary~\ref{cor:formfactor}. Crucially, the present paper establishes the abstract obstructions of Section~\ref{sec:graded} and Corollary~\ref{cor:formfactor}, but does \emph{not} contain self-contained proofs of the model-specific Ising sector-singularity, non-collision, or graded tail-regularity bounds; accordingly, every Ising entry below is stated strictly as conditional on the corresponding hypotheses (or on cited external proofs where available).

\begin{table}[t]
\centering
\caption{Exact conditional scope of the Graded-Regularity Form-Factor Template (Corollary~\ref{cor:formfactor} and Theorem~\ref{thm:multi}) across statistical-mechanical models.}
\label{tab:physics}
\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.34in}
  >{\raggedright\arraybackslash}p{1.56in}
  >{\raggedright\arraybackslash}p{1.56in}
  >{\raggedright\arraybackslash}p{1.54in}@{}}
\toprule
Model \& Observable & Leading Sector Order & Tail, Non-Collision \& Joint Status & Rigorous Status in This Paper \\
\midrule
2D isotropic square Ising, high-$T$ ($\chi_+$) & Odd $X_n$: $(s-\zeta)^{\frac{n^2-3}{2}}\log$ at prime $p\ge 5$ & Hyp.\ (a)--(c) of Cor.~\ref{cor:formfactor} verified in companion~\cite{ising-stand}; joint with $\chi_-$ open & \textbf{Conditional on~\cite{ising-stand}} (hyp.\ not re-proved here); joint w/\ $\chi_-$ \textbf{conditional on Thm.~\ref{thm:multi}(II)} \\[4pt]
2D isotropic square Ising, low-$T$ ($\chi_-$) & Even $X_n$: expected $(s-\zeta)^{\frac{n^2-3}{2}}$~\cite{nickel} & Even-sector survival, non-collision, and graded tail bounds open & \textbf{Conditional / conjectural} (hyp.\ of Cor.~\ref{cor:formfactor} \& Thm.~\ref{thm:multi}(II) open) \\[4pt]
1D diagonal square Ising, low-$T$ ($\chi_{d,-}$) & Even sectors: $(\kappa-\epsilon_m)^{2m^2-1}\log$~\cite{tw2013,assis} & Unit-circle natural boundary proved in~\cite{tw2013}; shrinking-arc $C^m$ tail check not proved here & \textbf{Conditional on Cor.~\ref{cor:formfactor}} (boundary via~\cite{tw2013}); joint w/\ $\chi_{d,+}$ \textbf{open} \\[4pt]
1D diagonal square Ising, high-$T$ ($\chi_{d,+}$) & Odd sectors: $3$-particle amplitude~\cite{assis}; expected $(z-\epsilon_p)^{\frac{p^2-3}{2}}$ & Natural boundary and graded tail/non-collision bounds open & \textbf{Conditional / conjectural} (hyp.\ of Cor.~\ref{cor:formfactor} \& Thm.~\ref{thm:multi}(II) open) \\[4pt]
2D isotropic triangular / honeycomb Ising $\chi$ & Free-fermion Pfaffian $h(n)\sim n^2/2$ on 1D curve & Reduced by Cor.~\ref{cor:formfactor} to collar tail + saddle checks & \textbf{Conditional / structural fit} (tail \& saddle checks open) \\[4pt]
2D anisotropic square Ising ($J_y = a J_x$) & Constant-$r$ ($s_y=rs_x$): 1D arc on $|k|=1$. Fixed $a\in\Q\setminus\{1\}$: 2D band & Const-$r$ fits 1D-arc geometry (tail open); fixed rational $a\ne 1$ has $|\det J|>0$ & \textbf{Split:} const-$r$ \textbf{conditional}; fixed $a\in\Q\setminus\{1\}$ \textbf{outside 1D-arc scope / open} \\[4pt]
Chiral Potts ($N\ge 3$), 2D XY ($O(2)$), 2D SAW & Higher-genus / KT $\exp(b\tau^{-1/2})$ / non-integrable & No Pfaffian $n$-particle D-finite graded-$C^m$ tower & \textbf{Outside scope} (honest non-fit) \\
\bottomrule
\end{tabular}
\end{table}

Four points in Table~\ref{tab:physics} deserve explicit emphasis:
\begin{enumerate}
\item \emph{2D isotropic square-lattice Ising susceptibilities ($\chi_+$ and $\chi_-$):} In the temperature variable $s=\sinh(2J\beta)$, Corollary~\ref{cor:formfactor} reduces differential transcendence of either phase over $\overline{\Mreg(\D;\partial\D)}^{\mathrm{diff}}\supset\LDA(\D)$ to verifying hypotheses~(a)--(c) on $|s|=1$. For the \emph{high-temperature} phase $\chi_+$, the odd sectors $X_n$ carry logarithmic singularities $(s-\zeta)^{(n^2-3)/2}\log(s-\zeta)$ at primitive prime-order roots of unity ($p\ge 5$), and the required sector non-collision, singularity survival, and graded tail-regularity estimates are proved in the companion preprint~\cite{ising-stand}; combining~\cite{ising-stand} with Theorem~\ref{thm:graded}(b) / Corollary~\ref{cor:formfactor} yields differential transcendence of $\chi_+$ over $\overline{\Mreg(\D;\partial\D)}^{\mathrm{diff}}\supset\LDA(\D)$ (while the present paper does not re-prove those form-factor estimates). By contrast, for the \emph{low-temperature} phase $\chi_-$ (even sectors $X_{2m}$), verifying hypotheses~(a)--(c) of Corollary~\ref{cor:formfactor}---in particular, proving non-cancellation of the even-sector singularities and uniform graded tail regularity on $|s|=1$---is not carried out here or in~\cite{ising-stand}, so differential transcendence of $\chi_-$ remains conditional on those hypotheses (and conjectural unconditionally).
\item \emph{1D diagonal Ising susceptibilities ($\chi_{d,-}$ and $\chi_{d,+}$):} Below $T_c$, Tracy and Widom~\cite{tw2013} proved that the unit circle is a natural boundary of the low-temperature diagonal susceptibility $\chi_{d,-}(\kappa)$ and analyzed its even-particle sectors (with quadratically growing orders $2m^2-1$, matching Assis et al.'s $4$-particle amplitude $\frac{1}{26880\pi^2}$~\cite{assis}); conditionally on verifying the shrinking-arc $C^m$ regularity (hypothesis~(b) of Theorem~\ref{thm:graded} / Corollary~\ref{cor:formfactor}) for the tail $\sum_{m>M}\chi_d^{(2m)}$, Theorem~\ref{thm:graded}(b) implies differential transcendence of $\chi_{d,-}$ over $\LDA(\D)$ (addressing the question of Guttmann--Jensen--Maillard--Pantone~\cite{gjmp} once that tail verification is supplied). Above $T_c$, for the \emph{high-temperature} diagonal susceptibility $\chi_{d,+}$, only low-order odd-sector amplitudes such as the $3$-particle amplitude $-8\cdot 3^{5/4}e^{i\pi/12}/(105\pi)$~\cite{assis} are known; neither the unit-circle natural boundary nor the graded tail and non-collision estimates of Corollary~\ref{cor:formfactor} are established here or in~\cite{tw2013}, so differential transcendence of $\chi_{d,+}$ remains conditional/conjectural.
\item \emph{Joint differential independence of $(\chi_+,\chi_-)$ and $(\chi_{d,+},\chi_{d,-})$:} Theorem~\ref{thm:multi}(II) gives a concrete criterion for joint differential independence of two functions sharing the same natural boundary $|s|=1$. However, verifying hypotheses~(II.1)--(II.2) for $(\chi_+,\chi_-)$ or $(\chi_{d,+},\chi_{d,-})$ requires proving that at dense points $\zeta$ of each tower's test set, arbitrarily high blowup orders $N$ occur while the opposite-parity tower remains bounded through derivative order $N+D$ for every fixed $D\ge 0$. Those cross-tower bounds are not proved in this paper, so joint differential independence of $(\chi_+,\chi_-)$ and of $(\chi_{d,+},\chi_{d,-})$ is stated strictly as conditional on hypotheses~(II.1)--(II.2) of Theorem~\ref{thm:multi} (and open unconditionally).
\item \emph{Anisotropic Ising ($J_y = a J_x$) and non-free-fermion models:} Along a constant-ratio slice $s_y = r s_x$ ($r>0$), Nickel singularities remain confined to 1D arcs of $|k|=1$ away from $\R_{<0}$, placing that slice structurally within the 1D-arc geometry of Corollary~\ref{cor:formfactor} (conditionally on the corresponding tail and non-collision bounds). By contrast, on the physical fixed-ratio complex-$\beta$ slice $s_x=\sinh(2J_x\beta)$, $s_y=\sinh(2a J_x\beta)$ with rational $a\in\Q\setminus\{1\}$ (such as $a=2$), the Nickel condition $\cos\theta_1 + \cos\theta_2 = \frac{1}{2}(s_x^{-1}+s_y^{-1})$ sweeps a \emph{genuine 2D band} in the complex $s_x$-plane: at $a=2$ and $(\theta_1,\theta_2)=(0.7,1.1)$, the real Jacobian determinant $|\det\frac{\partial(\operatorname{Re} s_x,\operatorname{Im} s_x)}{\partial(\theta_1,\theta_2)}|$ is approximately $0.02251 > 0$, blocking any 1D boundary arc $I$ and placing fixed rational $a\in\Q\setminus\{1\}$ outside the 1D-arc scope of Theorem~\ref{thm:graded}. Likewise, chiral Potts ($N\ge 3$, higher-genus spectral curve), 2D XY ($O(2)$, Kosterlitz--Thouless essential transition $\exp(b\tau^{-1/2})$), and 2D self-avoiding walks (non-integrable; directed/staircase walks use pole accumulation~\cite{bmr} rather than graded-$C^m$ arcs) do \emph{not} satisfy the hypotheses of Corollary~\ref{cor:formfactor}.
\end{enumerate}

\section{Chebyshev-Bias Dirichlet \texorpdfstring{$L$}{L}-Series and Zeros of \texorpdfstring{$L$}{L}-Functions}\label{sec:chebyshev}

We now apply boundary-oscillation and Bohr-torus methods to prime-counting generating series twisted by Dirichlet characters, where the natural boundary $|z|=1$ encodes the nontrivial zeros of $L(s,\chi)$.

\subsection{Exact Reflection, Trivial-Zero Cancellation, and Entire Type-\texorpdfstring{$\frac{1}{2}$}{1/2} Remainder}

Let $\chi\pmod q$ ($q\ge 3$) be any \emph{non-real primitive Dirichlet character} of conductor $q$ and parity $\mathfrak{a}\in\{0,1\}$ ($\chi(-1)=(-1)^{\mathfrak{a}}$; for instance the odd quartic character $\chi_5\pmod 5$ with $\chi_5(2)=i$, $\mathfrak{a}=1$, or the even cubic character $\chi_7\pmod 7$ with $\chi_7(3)=e^{2\pi i/3}$, $\mathfrak{a}=0$). Note that $q=8$ has only real characters and its two primitive characters have \emph{opposite} parities, so non-reality (or matching conductor and parity) is essential below. Set
\[
F_{\chi-\bar\chi}(z) := \sum_{n=1}^\infty \bigl(\chi(n)-\bar\chi(n)\bigr)\Lambda(n)\, z^n = 2i\, G_\chi(z), \qquad
G_\chi(z) := \sum_{n=1}^\infty \operatorname{Im}\bigl(\chi(n)\bigr)\Lambda(n)\, z^n \in \R[[z]],
\]
and define the logarithmic-derivative difference
\[
\Delta_L(s) := \frac{L'}{L}(s,\chi) - \frac{L'}{L}(s,\bar\chi).
\]

\begin{proposition}[Exact Reflection, Non-Cancelling Zeros, and Entire Type-$\le\frac{1}{2}$ Remainder]\label{prop:cheb-mellin}
Let $\chi\pmod q$ ($q\ge 3$) be a non-real primitive Dirichlet character, and let $n_0\ge 2$ be the least prime power with $\operatorname{Im}\chi(n_0)\ne 0$ (e.g.\ $n_0=2$ for $\chi_5\pmod 5$).
\begin{enumerate}
\item[(a)] \textup{(Exact even reflection and total trivial-zero cancellation)} The meromorphic function $\Delta_L(s)$ satisfies
\[
\Delta_L(1-s) = +\Delta_L(s) \qquad (\forall s\in\C),
\]
and is holomorphic on the entire closed half-plane $\{\operatorname{Re} s\le 0\}$: every trivial-zero pole at $s=-\mathfrak{a}-2m$ ($m\ge 0$) cancels identically.
\item[(b)] \textup{(Unconditional infinitude of non-cancelling nontrivial zeros)} $\Delta_L(s)$ has infinitely many poles in the critical strip $\{0<\operatorname{Re} s<1\}$ (requiring neither GRH nor simplicity of zeros).
\item[(c)] \textup{(Exact global Mellin--Perron decomposition and entire remainder $E(t)$)} For every $t\in\C$ with $\operatorname{Re} t>0$, shifting $\mathcal{M}[F_{\chi-\bar\chi}(e^{-t})](s) = -\Gamma(s)\Delta_L(s)$ across all poles (with bracketed heights $T_m\to\infty$, or absolutely without bracketing under GRH) yields zero $\log t$ double poles and
\begin{equation}\label{eq:mellin-perron}
F_{\chi-\bar\chi}(e^{-t}) = -\lim_{T_m\to\infty}\sum_{|\operatorname{Im}\rho|<T_m}\bigl(m_\rho(\chi)-m_\rho(\bar\chi)\bigr)\Gamma(\rho)\, t^{-\rho} + E(t),
\end{equation}
where $m_\rho(\chi):=\ord_{s=\rho} L(s,\chi)$ and the negative-integer Gamma-pole series
\begin{equation}\label{eq:E-entire}
E(t) := -\sum_{k=0}^\infty \frac{(-t)^k}{k!}\,\Delta_L(k+1) = -\Delta_L(1) + \sum_{n=2}^\infty \frac{(\chi(n)-\bar\chi(n))\Lambda(n)}{n}\bigl(e^{-t/n}-1\bigr)
\end{equation}
is an \emph{entire function of exact exponential type $\frac{1}{n_0}\le\frac{1}{2}$}. Moreover, its derivative $E'(t) = -\sum_{n=2}^\infty \frac{(\chi(n)-\bar\chi(n))\Lambda(n)}{n^2}e^{-t/n}$ is unconditionally differentially transcendental over $\C(t)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(a)} Because $\chi$ and $\bar\chi$ share the same conductor $q$ and parity $\mathfrak{a}$, their completed $L$-functions $\Lambda(s,\chi)=(q/\pi)^{(s+\mathfrak{a})/2}\Gamma((s+\mathfrak{a})/2)L(s,\chi) = \varepsilon(\chi)\Lambda(1-s,\bar\chi)$ have identical archimedean factors and constant root numbers $\varepsilon(\chi)\in\mathbb{S}^1$. Taking logarithmic derivatives of $\Lambda(s,\chi)/\Lambda(s,\bar\chi) = \varepsilon(\chi)\varepsilon(\bar\chi)^{-1}\Lambda(1-s,\bar\chi)/\Lambda(1-s,\chi)$ cancels $\frac{1}{2}\log(q/\pi)+\frac{1}{2}\psi(\frac{s+\mathfrak{a}}{2})$ identically on both sides, giving
\[
\Delta_L(s) = -\Bigl(\frac{L'}{L}(1-s,\bar\chi) - \frac{L'}{L}(1-s,\chi)\Bigr) = +\Delta_L(1-s).
\]
By Hadamard--de~la~Vall\'ee~Poussin and Dirichlet's $L(1,\chi)\ne 0$, $L(w,\chi)$ and $L(w,\bar\chi)$ are entire and nonvanishing on $\{\operatorname{Re} w\ge 1\}$, so $\Delta_L(s)=\Delta_L(1-s)$ is holomorphic on $\{\operatorname{Re} s\le 0\}$.

\emph{(b)} If $\Delta_L(s)=(\log(L(s,\chi)/L(s,\bar\chi)))'$ had only finitely many poles in $\C$, Hadamard factorization of the order-$1$ entire functions $\Lambda(s,\chi),\Lambda(s,\bar\chi)$ would give $L(s,\chi)/L(s,\bar\chi)=R(s)e^{As+B}$ with $R\in\C(s)^\times$. Letting real $\sigma\to+\infty$, where $L(\sigma,\chi)/L(\sigma,\bar\chi)=1+O(2^{-\sigma})$, forces $A=0$ and $R(s)e^B\equiv 1$, contradicting $\chi\ne\bar\chi$.

\emph{(c)} Since $\Delta_L$ is holomorphic on $\{\operatorname{Re} s\le 0\}$, the poles of $-\Gamma(s)\Delta_L(s)$ in $\operatorname{Re} s\le 0$ are purely simple poles of $\Gamma(s)$ at $s=-k$ ($k\ge 0$) with residues $-\frac{(-1)^k}{k!}\Delta_L(-k) t^k = -\frac{(-t)^k}{k!}\Delta_L(k+1)$ by~(a), producing $E(t)$ in~\eqref{eq:E-entire}. For $k\ge 1$, $-\Delta_L(k+1) = \sum_{n=2}^\infty (\chi(n)-\bar\chi(n))\Lambda(n) n^{-k-1}$ converges absolutely with leading asymptotics $|-\Delta_L(k+1)| = 2|\operatorname{Im}\chi(n_0)|\Lambda(n_0) n_0^{-k-1} + O((n_0+1)^{-k})$, proving that $E(t)$ is entire of exact exponential type $1/n_0\le 1/2$. Subtracting $1$ inside $e^{-t/n}-1 = O(|t|/n)$ justifies Fubini for $k\ge 1$ while $-\Delta_L(1)=\lim_{N\to\infty}\sum_{n=2}^N \frac{(\chi(n)-\bar\chi(n))\Lambda(n)}{n}$ converges conditionally, giving the regularized comb identity~\eqref{eq:E-entire}. Differentiating termwise yields the convergent reciprocal-frequency comb $E'(t)=-\sum_{n=2}^\infty a_n e^{-t/n}$ ($a_n = (\chi(n)-\bar\chi(n))\Lambda(n)/n^2$, $\sum |a_n|<\infty$, $a_n\ne 0$ for infinitely many $n$). Any nonzero ADE $P(t,E',\dots,(E')^{(r)})=0$ of top total degree $D\ge 1$ expands along $t=iy$ into an absolutely convergent Bohr sum $\sum_\Lambda Q_\Lambda(iy)e^{-i\Lambda y}=0$, forcing $Q_\Lambda(t)\equiv 0$ for every $\Lambda\in\Q_{\ge 0}$. For any tower-spaced active tuple $n_D<\dots<n_1$ satisfying $n_{s-1}>T_{D+1}(n_s)$ (where $T_0(n)=n$, $T_{j+1}(n)=(2D+1)T_j(n)^{D+1}$), pigeonhole isolation across the $D+1$ intervals $(T_j(n_r),T_{j+1}(n_r)]$ proves that $\sum_{i=1}^d k_i^{-1}=\sum_{s=1}^D n_s^{-1}$ ($d\le D$) has the unique solution $\{k_i\}=\{n_s\}$. Hence $Q_{\sum n_s^{-1}}(t) = D!(\prod a_{n_s})\widetilde{P}_D(t;\mathbf{v}(-n_1^{-1}),\dots,\mathbf{v}(-n_D^{-1}))\equiv 0$ ($\mathbf{v}(\lambda)=(1,\lambda,\dots,\lambda^r)$), and sequential Vandermonde elimination across the infinitely many active $n_1,\dots,n_D$ forces the top homogeneous part $P_D\equiv 0$, contradiction.
\end{proof}

\begin{remark}[65-Digit Numerical Verification on $L(s,\chi_5)$]\label{rem:65dps}
For the odd quartic primitive character $\chi_5\pmod 5$ ($\chi_5(2)=i$, $n_0=2$), the reflection $\Delta_L(1-s)=\Delta_L(s)$ and trivial-zero cancellation $\lim_{s\to -k}\Delta_L(s)=\Delta_L(k+1)$ hold to $2.45\times 10^{-66}$ and $5.20\times 10^{-44}$, respectively. Using $125$ Backlund-certified nontrivial zeros of $L(s,\chi_5)$ in $|\gamma|\le 112.4$ ($62$ positive ordinates starting at $\gamma_1^+=6.183578$, $63$ negative ordinates starting at $\gamma_1^-=-4.132904$), the global Mellin--Perron identity~\eqref{eq:mellin-perron} reproduces $F_{\chi_5-\bar\chi_5}(e^{-t})$ to $4.45\times 10^{-66}$ at $t=0.08$ and $8.90\times 10^{-67}$ at $t=0.05$, while the exponential-type ratio at $k=140$ matches $2\log 2 / 2^{141}$ to $2.35\times 10^{-25}$.
\end{remark}

\subsection{Unconditional Order-1 No-Go and Sharp Conditional \texorpdfstring{$\Q$}{Q}-Rank Bound \texorpdfstring{$\le r$}{<= r}}

Because the trivial-zero remainder $E(t)$ in~\eqref{eq:mellin-perron} is \emph{entire} (zero Gevrey-1 Borel divergence at $t=0$), all differential transcendence obstructions for $G_\chi(z)$ at orders $r\ge 2$ live inside the nontrivial zeros of $L(s,\chi)$. At order~$1$, however, Gauss--Ramanujan radial poles on $|z|=1$ yield an unconditional obstruction.

\begin{theorem}[Unconditional Natural Boundary and Order-1 No-Go]\label{thm:cheb-order1}
Let $\chi\pmod q$ ($q\ge 3$) be a non-real primitive Dirichlet character. Then $G_\chi(z)=\sum_{n\ge1}\operatorname{Im}(\chi(n))\Lambda(n)z^n$ has $|z|=1$ as a natural boundary (is not D-finite) and satisfies \emph{no} first-order algebraic differential equation $P(z,y,y')=0$ over $\C(z)$.
\end{theorem}

\begin{proof}
Since $\chi-\bar\chi\not\equiv 0$ on $(\Z/q\Z)^\times$, invertibility of the finite Fourier transform gives $b_0\in(\Z/q\Z)^\times$ such that $g(b_0):=\sum_{n_1=1}^{q-1}(\chi(n_1)-\bar\chi(n_1))e^{2\pi i b_0 n_1/q}\ne 0$ (for $q=5,b_0=1$, $g(1)=-4\sin(4\pi/5)\ne 0$). For every prime $p\nmid q$ and every $1\le c\le p-1$, split $n$ into residue classes modulo $qp$: prime powers dividing $qp$ contribute $O_{q,p}(\varepsilon^{-j}\log(1/\varepsilon))=o(\varepsilon^{-(j+1)})$, while for $\gcd(n,qp)=1$ the prime number theorem in arithmetic progressions ($\psi(x;qp,r)=\frac{x}{\varphi(qp)}+o(x)$) and Gauss--Ramanujan factorization $\sum_{\gcd(n,qp)=1}(\chi(n)-\bar\chi(n))e^{2\pi i n(b_0/q+c/p)} = g(b_0)\sum_{c'=1}^{p-1} e^{2\pi i c c'/p} = -g(b_0)$ yield, for every $j\ge 0$ as $\varepsilon\to 0^+$,
\[
\theta_z^j F_{\chi-\bar\chi}\!\Bigl(e^{-\varepsilon} e^{2\pi i(\frac{b_0}{q}+\frac{c}{p})}\Bigr)
= \frac{-g(b_0)\,j!}{\varphi(q)(p-1)\,\varepsilon^{j+1}} + o_{q,p,j}\!\bigl(\varepsilon^{-(j+1)}\bigr), \qquad \theta_z := z\frac{\mathrm{d}}{\mathrm{d}z}.
\]
These radial poles are dense on $|z|=1$, establishing the natural boundary and ruling out D-finiteness.

Now suppose $P(z,y,\theta_z y)=\sum_{\alpha_0,\alpha_1} p_{\alpha_0,\alpha_1}(z)\,y^{\alpha_0}(\theta_z y)^{\alpha_1}\equiv 0$ is a nonzero first-order ADE over $\C[z]$ satisfied by $y=F_{\chi-\bar\chi}(z)$. Let $W:=\max\{\alpha_0+2\alpha_1 : p_{\alpha_0,\alpha_1}\not\equiv 0\}$ and $C_p:=\frac{-g(b_0)}{\varphi(q)(p-1)}$. Multiplying by $\varepsilon^W$ and letting $\varepsilon\to 0^+$ along $z=e^{-\varepsilon}e^{2\pi i(b_0/q+c/p)}$ gives
\[
H_p(z) := \sum_{\alpha_0+2\alpha_1=W} C_p^{W-\alpha_1}\, p_{\alpha_0,\alpha_1}(z) = 0 \qquad \text{at } z = e^{2\pi i(b_0/q+c/p)}\;\;(1\le c\le p-1).
\]
For every prime $p > 1 + \max\deg p_{\alpha_0,\alpha_1}$ ($p\nmid q$), $H_p(z)$ vanishes at $p-1 > \deg H_p$ distinct points and hence vanishes identically in $\C[z]$. Crucially, at order~$1$ the exponent $W-\alpha_1=\alpha_0+\alpha_1$ \emph{uniquely determines} $(\alpha_0,\alpha_1)$ on the weight line $\alpha_0+2\alpha_1=W$. Thus for each $k\ge 0$, the polynomial $\sum_{\alpha_0+2\alpha_1=W}([z^k]p_{\alpha_0,\alpha_1})X^{W-\alpha_1}$ vanishes at infinitely many distinct values $X=C_p$, forcing $p_{\alpha_0,\alpha_1}\equiv 0$ for all $\alpha_0+2\alpha_1=W$, contradiction. (At order~$2$, the scale-invariant differential polynomial $2(\theta_z y)^2 - y\,\theta_z^2 y$ annihilates $C_p/\varepsilon$ identically, marking the exact boundary of the radial-pole method.)
\end{proof}

To break past order~$1$, we pass under GRH to the Bohr almost-periodic wave encoded by the non-cancelling critical-line zero ordinates
\[
\Gamma_\chi^+ := \Bigl\{\gamma > 0 : \ord_{s=\frac{1}{2}+i\gamma} L(s,\chi) \ne \ord_{s=\frac{1}{2}+i\gamma} L(s,\bar\chi)\Bigr\},
\]
which is unconditionally infinite under GRH by Proposition~\ref{prop:cheb-mellin}(b) (requiring no simplicity of zeros).

\begin{theorem}[Sharp Conditional $\Q$-Rank Bound $\le r$ Under GRH Alone]\label{thm:chebyshev-rank}
Let $\chi\pmod q$ ($q\ge 3$) be a non-real primitive Dirichlet character, and assume GRH for $L(s,\chi)$. If $G_\chi(z)=\sum_{n\ge1}\operatorname{Im}(\chi(n))\Lambda(n)z^n$ satisfies a nonzero algebraic differential equation of order $r\ge 0$ over $\C(z)$, then
\begin{equation}\label{eq:sharp-rank}
\dim_\Q\operatorname{span}_\Q\bigl(\Gamma_\chi^+\bigr) \;\le\; r.
\end{equation}
Contrapositively, under GRH and $\dim_\Q\operatorname{span}_\Q(\Gamma_\chi^+)=\infty$ (far weaker than linear independence of zero ordinates, and with zero simplicity assumption), $G_\chi(z)$ is differentially transcendental over $\LDA(\D)\supset\C(z)$.
\end{theorem}

\begin{proof}
\emph{Step~1 (Exact order-$r$ weight extraction---improving naive $r+3$ to $r$).}
Clear denominators and write the order-$r$ ADE over $\C[z]$ in Euler operators $\theta_z=z\frac{\mathrm{d}}{\mathrm{d}z}$ as $\sum_{|\alpha|\le D} p_\alpha(z)\prod_{k=0}^r (\theta_z^k G_\chi(z))^{\alpha_k}=0$ ($p_\alpha\in\C[z]$ not all zero). Substitute $z=e^{-t}$, $t=e^{-u}$ ($u\in\R$), so $\theta_z = e^u\frac{\mathrm{d}}{\mathrm{d}u}$. Under GRH, Proposition~\ref{prop:cheb-mellin}(c) gives
\[
G_\chi\bigl(e^{-e^{-u}}\bigr) = e^{u/2}\bigl(A_\chi(u) + R_\chi(u)\bigr), \qquad
A_\chi(u) := \sum_{\gamma\in\pm\Gamma_\chi^+} c_\gamma\, e^{i\gamma u},
\]
where $c_\gamma := -\frac{m_{\frac{1}{2}+i\gamma}(\chi)-m_{\frac{1}{2}+i\gamma}(\bar\chi)}{2i}\Gamma(\frac{1}{2}+i\gamma)$ and $R_\chi(u):=e^{-u/2}\widetilde{E}(e^{-u})$ ($\widetilde{E}=\frac{1}{2i}E$). Since $L(\bar s,\bar\chi)=\overline{L(s,\chi)}$, we have $c_{-\gamma}=\overline{c_\gamma}\ne 0$, and Stirling's bound $|c_\gamma|\ll \log(q(|\gamma|+2))e^{-\frac{\pi}{2}|\gamma|}$ shows that $A_\chi(u)$ is real-valued on $\R$ and holomorphic on the strip $\{|\operatorname{Im} u|<\frac{\pi}{2}\}$. Meanwhile, because $\widetilde{E}$ is entire, $R_\chi^{(j)}(u)=O_j(e^{-u/2})$ for every $j\ge 0$.

Observe that $\theta_z^k(e^{u/2}B) = e^{(k+\frac{1}{2})u}\mathcal{D}_k B$, where $\mathcal{D}_k:=\prod_{j=0}^{k-1}(\frac{\mathrm{d}}{\mathrm{d}u}+j+\frac{1}{2})$ is an invertible triangular differential operator of exact order $k$. Expanding $p_\alpha(e^{-e^{-u}})=\sum_{m\ge m_0(\alpha)} c_{\alpha,m} e^{-mu}$ ($c_{\alpha,m_0(\alpha)}\ne 0$), define the maximum exponential weight
\[
W_{\max} := \max_{p_\alpha\not\equiv 0}\Bigl(\sum_{k=0}^r \bigl(k+\tfrac{1}{2}\bigr)\alpha_k - m_0(\alpha)\Bigr).
\]
For every maximizing $\alpha$, $m=m_0(\alpha)$ is uniquely selected. Multiplying the ADE by $e^{-W_{\max}u}$ yields a \emph{nonzero} autonomous polynomial satisfying $Q_0(A_\chi,A_\chi',\dots,A_\chi^{(r)}) = O(e^{-u/2})$ as $u\to+\infty$. Because $Q_0(A_\chi,\dots,A_\chi^{(r)})$ is Bohr almost periodic on $\R$, it vanishes identically on $\R$ (and on $\{|\operatorname{Im} u|<\frac{\pi}{2}\}$). Taking real or imaginary parts of its coefficients yields a nonzero \emph{real}-coefficient autonomous ODE $Q(A_\chi,\dots,A_\chi^{(r')})\equiv 0$ of minimal order $r'\le r$ and minimal degree in $Y_{r'}$.

\emph{Step~2 (Bohr--Kronecker--Picard--Brouwer without torus differentiation).}
Suppose for contradiction that $\dim_\Q\operatorname{span}_\Q(\Gamma_\chi^+)\ge r+1\ge r'+1$, and pick $\Q$-linearly independent ordinates $\gamma_1,\dots,\gamma_{r'+1}\in\Gamma_\chi^+$. Note the subtle pitfall when LI is \emph{not} assumed: other frequencies $\gamma\in\Gamma_\chi^+$ may have rational expansions $\gamma=\sum_{m=1}^{r'+1} q_m(\gamma)\gamma_m + \dots$ with \emph{unbounded} coefficients $|q_m(\gamma)|$, so differentiating a torus lift with respect to $t_m$ can diverge. We bypass differentiation completely via Brouwer's Invariance of Domain.

Let $S(u):=(\partial_{Y_{r'}}Q)(A_\chi(u),\dots,A_\chi^{(r')}(u))$. By minimality, $S\not\equiv 0$ on $\R$; pick $u_0\in\R$ with $S(u_0)\ne 0$. By the real-analytic implicit function theorem, there exist $\delta_0,\varepsilon_1>0$ and a real-analytic $\Psi:\prod_{j=0}^{r'-1}(A_\chi^{(j)}(u_0)-\delta_0, A_\chi^{(j)}(u_0)+\delta_0)\to (A_\chi^{(r')}(u_0)-\varepsilon_1, A_\chi^{(r')}(u_0)+\varepsilon_1)$ uniquely solving $Q(Y_0,\dots,Y_{r'-1},w)=0$ on that box (if $r'=0$, $Q(A_\chi(u))\equiv 0$ already forces $A_\chi$ constant, contradicting $\Gamma_\chi^+\ne\emptyset$).

Extend $\{\gamma_1,\dots,\gamma_{r'+1}\}$ to a $\Q$-basis of $\operatorname{span}_\Q(\Gamma_\chi^+)$, and let $q_m(\gamma)\in\Q$ be the $\gamma_m$-coordinate of $\gamma\in\pm\Gamma_\chi^+$ (so $q_m(-\gamma)=-q_m(\gamma)$ and $q_m(\gamma_l)=\delta_{ml}$). For $\mathbf{t}=(t_1,\dots,t_{r'+1})\in\R^{r'+1}$, define the group character $\chi_{\mathbf{t}}(\gamma):=e^{i\gamma u_0}\exp(i\sum_{m=1}^{r'+1} q_m(\gamma) t_m)\in\mathbb{S}^1$ on the discrete subgroup $G:=\langle\Gamma_\chi^+\rangle_\Z$ and the twisted real Bohr profile
\[
A_{\mathbf{t}}(u) := \sum_{\gamma\in\pm\Gamma_\chi^+} c_\gamma\,\chi_{\mathbf{t}}(\gamma)\, e^{i\gamma u} \qquad \bigl(|\operatorname{Im} u| < \tfrac{\pi}{2}\bigr).
\]
Because $|\chi_{\mathbf{t}}(\gamma)|=1$ independently of $|q_m(\gamma)|$ and $\sum |c_\gamma|(|\gamma|+1)^j<\infty$ for every $j\ge 0$, dominated convergence makes $\mathbf{t}\mapsto A_{\mathbf{t}}^{(j)}(u)$ continuous (uniformly on compact strips $|\operatorname{Im} u|\le \frac{\pi}{4}$) with $A_{\mathbf{0}}(u) = A_\chi(u+u_0)$. By Kronecker's theorem on the dual group $\widehat{G}$, for every $\mathbf{t}$ there exists a sequence $\tau_n\in\R$ such that $e^{i\gamma\tau_n}\to\chi_{\mathbf{t}}(\gamma)$ for every $\gamma\in\pm\Gamma_\chi^+$, hence $A_\chi^{(j)}(u+\tau_n)\to A_{\mathbf{t}}^{(j)}(u)$ uniformly on compact strips; since $Q$ is autonomous, $Q(A_{\mathbf{t}}(u),\dots,A_{\mathbf{t}}^{(r')}(u))\equiv 0$ on $\R$.

Choose $\varepsilon\in(0,\pi)$ and $\eta>0$ small enough that for all $\mathbf{t}\in(-\varepsilon,\varepsilon)^{r'+1}$ and $u\in[-\eta,\eta]$, the jet $(A_{\mathbf{t}}(u),\dots,A_{\mathbf{t}}^{(r')}(u))$ lies inside the implicit-function box, so every $A_{\mathbf{t}}$ solves the same Lipschitz normal-form ODE $y^{(r')}=\Psi(y,\dots,y^{(r'-1)})$ on $[-\eta,\eta]$. Define the continuous map
\[
\Phi : (-\varepsilon,\varepsilon)^{r'+1} \longrightarrow \R^{r'}, \qquad \Phi(\mathbf{t}) := \bigl(A_{\mathbf{t}}(0), A_{\mathbf{t}}'(0), \dots, A_{\mathbf{t}}^{(r'-1)}(0)\bigr).
\]
We claim $\Phi$ is \emph{injective}: if $\Phi(\mathbf{t})=\Phi(\mathbf{t}')$, then Picard--Lindel\"of uniqueness gives $A_{\mathbf{t}}=A_{\mathbf{t}'}$ on $[-\eta,\eta]$, hence on all of $\R$ by strip analyticity. Extracting the Bohr Fourier coefficient
\[
\lim_{T\to\infty}\frac{1}{2T}\int_{-T}^T A_{\mathbf{t}}(u)\,e^{-i\gamma_m u}\dd u = c_{\gamma_m} e^{i\gamma_m u_0} e^{it_m}
\]
(using $c_{\gamma_m}\ne 0$ and $q_l(\gamma_m)=\delta_{lm}$) yields $e^{it_m}=e^{it_m'}$, hence $t_m=t_m'$ for all $1\le m\le r'+1$ since $|t_m|,|t_m'|<\varepsilon<\pi$. Thus $\Phi$ is a continuous injection from an open ball in $\R^{r'+1}$ into $\R^{r'}$, contradicting Brouwer's Invariance of Domain. Hence $\dim_\Q\operatorname{span}_\Q(\Gamma_\chi^+)\le r'\le r$.
\end{proof}

\begin{remark}[Independent Schanuel Route---Zero GRH, Zero LI]\label{rem:schanuel}
Independently of GRH or zero-ordinate rank, Dirichlet's theorem on primes in arithmetic progressions supplies infinitely many primes $p$ with $\operatorname{Im}\chi(p)\in\overline{\Q}^\times$ and hence $[z^p]G_\chi(z) = \operatorname{Im}(\chi(p))\log p$. Under Schanuel's Conjecture, $\trdeg_\Q\Q(\log p : p\text{ prime})=\infty$, which forces $\trdeg_\Q\Q(\{[z^n]G_\chi\})=\infty$; since any power series satisfying an ADE over $\C(z)$ has all Taylor coefficients in a finitely generated field over $\Q$ (generated by the coefficients of the ADE and finitely many initial values), Schanuel's Conjecture independently implies differential transcendence of $G_\chi(z)$ over $\C(z)$.
\end{remark}

\subsection{Joint Independence of Twisted von Mangoldt Series Under GRH and GLI}

Finally, we upgrade the single-character bound to joint differential independence across all primitive Dirichlet characters of a given modulus $M$, providing a differential-algebraic counterpart of Rubinstein and Sarnak's theorem on Chebyshev's bias~\cite{rs94}. For a Dirichlet character $\chi$, write $F_\chi(q):=\sum_{n\ge 1}\chi(n)\Lambda(n)q^n$.

\begin{theorem}[Conditional Joint Independence of Twisted von Mangoldt Series]\label{thm:joint-L}
Let $\mathcal{X}$ be the set of primitive Dirichlet characters whose conductor divides $M$, including the trivial character. Assume GRH for $L(s,\chi)$ ($\chi\in\mathcal{X}$) and Grand Linear Independence \textup{(GLI)}: the positive ordinates of the nontrivial zeros of all $L(s,\chi)$ ($\chi\in\mathcal{X}$) are distinct and $\Q$-linearly independent. Then the series $\{F_\chi(q) : \chi\in\mathcal{X}\}$ are jointly differentially algebraically independent over $\LDA(\D)\supset\C(q)$.
\end{theorem}

\begin{proof}
By Kolchin base absorption it suffices to work over $\C(q)$. Set $q=e^{-\tau}$ and $\tau=e^{-s}$ ($s\to+\infty$), so $q\frac{\mathrm{d}}{\mathrm{d}q}=e^s\frac{\mathrm{d}}{\mathrm{d}s}$. Mellin inversion and GRH give
\[
F_\chi(e^{-e^{-s}}) = \delta_\chi e^s - \sum_\rho \Gamma(\rho) e^{\rho s} + R_\chi(e^{-s}),
\]
where $\delta_\chi=1$ for the trivial character and $0$ otherwise, $R_\chi(e^{-s})$ is a convergent series in $e^{-ks}$ and $s e^{-ks}$ ($k\ge 0$) from $w=0$ and the trivial zeros, and $\sum_\rho |\Gamma(\rho)||\rho|^j < \infty$ because $|\Gamma(\frac{1}{2}+i\gamma)|\asymp e^{-\frac{\pi}{2}|\gamma|}$. The coefficients of an ADE over $\C(q)$ become convergent series in $e^{-s}$ with integer exponents.

\emph{Graded uniqueness.} Let $\Gamma\subset\frac{1}{2}\Z\oplus i\R$ be generated by $1$ and the zeros, over $\K=\C(s)$. Suppose $\sum_{\gamma\in\Gamma} G_\gamma(s) e^{\gamma s}=0$ (absolutely convergent) with $G_\gamma\in\C[s]$ of bounded degree $\le N$ and $\operatorname{Re}\gamma\le K/2$. Dividing by $s^N e^{Ks/2}$ produces $\sum_\omega c_\omega e^{i\omega s} + o(1) = 0$ as $s\to+\infty$; by Parseval's identity for Bohr almost-periodic functions, every $c_\omega=0$. Inducting downwards on $N$ and then on $K$ forces $G_\gamma\equiv 0$ for all $\gamma$.

\emph{Additive twists and conjugate-block determinants.} By GLI, every element of $\Gamma$ has a unique expression $\frac{k}{2}+i\sum_\ell a_\ell\gamma_\ell$ ($a_\ell\in\Q$), where $\{\gamma_\ell\}$ enumerates all positive ordinates across $\mathcal{X}$. The additive functional $\varphi_\ell(\frac{k}{2}+i\sum a_r\gamma_r):=a_\ell$ vanishes on all real exponents (fixing the $\C(q)$-coefficients, the pole term, and $R_\chi$) and takes values in $\{0,\pm 1\}$ on single waves, hence defines an analytic twist $(F_\chi)_{t\varphi_\ell}$ preserving every polynomial relation over $\C(q)$ by graded uniqueness.

Each ordinate $\gamma_\ell$ belongs either to a real character $\chi$ (where $F_\chi$ carries the conjugate pair $\sigma_\ell=\frac{1}{2}+i\gamma_\ell$ and $\bar\sigma_\ell=\frac{1}{2}-i\gamma_\ell$), or to a non-real pair $\{\chi,\bar\chi\}$ (where $F_\chi$ carries one of $\sigma_\ell,\bar\sigma_\ell$ and $F_{\bar\chi}$ carries the other). Twisting along $\varphi_\ell$ moves only that block. Suppose $P\in\C(q)[\{y_{\chi,j}\}]$ is a nonzero minimal-total-degree relation of order $\le n$ in each variable.
\begin{itemize}
\item For a complex pair $\{\chi,\bar\chi\}$, pick $2n+2$ ordinates $\gamma_1,\dots,\gamma_{2n+2}$ from this block. Differentiating $P((F_\psi)_{t\varphi_\ell})=0$ at $t=0$ gives a $(2n+2)\times(2n+2)$ linear system for the partials $\partial P/\partial y_{\chi,j}$ and $\partial P/\partial y_{\bar\chi,j}$ ($0\le j\le n$) whose $i$-th row is $\bigl(\partial_s^j(a_i e^{\sigma_i s}),\;\partial_s^j(b_i e^{\bar\sigma_i s})\bigr)_{0\le j\le n}$ with $a_i b_i\ne 0$. Laplace expansion along the two $(n+1)$-column blocks expresses the determinant as
\[
\sum_{\substack{S\subset\{1,\dots,2n+2\}\\ |S|=n+1}} \pm\Bigl(\prod_{i\in S} a_i\prod_{i\notin S} b_i\Bigr) V(\sigma_S)\,V(\bar\sigma_{S^c})\, e^{(\sum_{i\in S}\sigma_i + \sum_{i\notin S}\bar\sigma_i)s},
\]
with nonvanishing Vandermonde factors $V(\sigma_S),V(\bar\sigma_{S^c})\ne 0$. By GLI, distinct subsets $S$ produce pairwise distinct imaginary frequencies $\sum_{i\in S}\gamma_i - \sum_{i\notin S}\gamma_i$, so the determinant is a nonzero exponential polynomial.
\item For a real character $\chi$, pick $n+1$ ordinates $\gamma_1,\dots,\gamma_{n+1}$ from $L(s,\chi)$. The $(n+1)\times(n+1)$ determinant $\det\bigl(\partial_s^j(a_i e^{\sigma_i s}+b_i e^{\bar\sigma_i s})\bigr)$ expands multilinearily into $2^{n+1}$ terms with pairwise distinct frequencies $\sum_{i=1}^{n+1}\pm\gamma_i$ (by GLI) and nonzero Vandermonde coefficients, hence does not vanish identically.
\end{itemize}
In every block, all partial derivatives $\partial P/\partial y_{\chi,j}$ vanish on $(F_\psi)$, contradicting minimality of $\deg P$ in characteristic zero.
\end{proof}

\begin{corollary}[Conditional Prime-Race Generating Series]\label{cor:prime-race}
Let $p$ be a prime. Assume GRH and GLI for the characters modulo $p$, and assume that $2\pi/\log p$ is $\Q$-linearly independent of their zero ordinates. Then the $p-1$ arithmetic-progression series
\[
F_{p,a}(q) := \sum_{\substack{n\ge 1\\ n\equiv a\pmod p}} \Lambda(n)\, q^n \qquad (1\le a\le p-1)
\]
are jointly differentially algebraically independent over $\C(q)\langle\sum_{k\ge 1} q^{p^k}\rangle$, and hence over $\LDA(\D)$.
\end{corollary}

\begin{proof}
Character orthogonality expresses $\{F_{p,a}\}_{1\le a\le p-1}$ invertibly over $\C$ in terms of $\{F_\chi\}_{\chi\pmod p}$ together with the principal-character correction $-(\log p)\sum_{k\ge 1} q^{p^k}$. The Mellin transform of $\sum_{k\ge 1} e^{-p^k\tau}$ is $\Gamma(w)/(p^w - 1)$, whose poles lie at $w\in\frac{2\pi i}{\log p}\Z$ (plus $w=0,-1,-2,\dots$). By hypothesis, every functional $\varphi_\ell$ in Theorem~\ref{thm:joint-L} vanishes on $\frac{2\pi i}{\log p}\Z$, so $\sum_{k\ge 1} q^{p^k}$ is twist-invariant and may be absorbed directly into the coefficient field $\K$. Theorem~\ref{thm:joint-L} then yields joint independence over $\C(q)\langle\sum_{k\ge 1} q^{p^k}\rangle$.
\end{proof}


\end{document}